\RequirePackage{fix-cm}
\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb}

\usepackage[scaled=.93]{helvet}
\usepackage[protrusion=true,expansion=true]{microtype}
\usepackage[left=26mm,right=26mm,top=24.5mm,bottom=24mm,headheight=22pt,headsep=19pt,footskip=31pt]{geometry}
\usepackage{booktabs,array,tabularx,fancyhdr,tikz}
\usetikzlibrary{arrows.meta}
\usepackage{hyperref}
\definecolor{ink}{HTML}{18293B}
\definecolor{blue}{HTML}{075F65}
\definecolor{accent}{HTML}{984528}
\definecolor{slate}{HTML}{42586B}
\definecolor{line}{HTML}{AFBFC3}
\definecolor{wash}{HTML}{EEF5F4}
\hypersetup{colorlinks=true,linkcolor=blue,urlcolor=blue,citecolor=blue,
  pdftitle={Reconstructing Quantum Theory from Physical Operations},
  pdfauthor={Yangcheng Li},
  pdfsubject={From operational postulates to the physics of the apparatus. An introduction to Quantum Reconstruction from Operational Principles, edition 137},
  pdfkeywords={quantum foundations, operational reconstruction, purification, quantum instruments, local tomography, dimension growth},
  pdfdisplaydoctitle=true,bookmarksopen=true,pdfstartview=FitH}
\newcommand{\site}{https://liyc-math.github.io/quantum-reconstruction.html}
\newcommand{\edition}{https://liyc-math.github.io/quantum-reconstruction/r000001-be05fb3540ee}
\newcommand{\bk}[2]{\href{\edition/monograph.pdf\#page=#1}{#2}}
\newcommand{\thm}[2]{\bk{#1}{Theorem~#2}}
\newcommand{\titlestudy}{\emph{Quantum Reconstruction from Operational Principles}}
\newcommand{\email}{\href{mailto:liyc@m.scnu.edu.cn}{liyc@m.scnu.edu.cn}}
\newcommand{\smalltype}{\sffamily\fontsize{9.3}{11.8}\selectfont}
\newcommand{\caps}[1]{{\sffamily\bfseries\fontsize{9}{11}\selectfont\textls[90]{#1}}}
\newcommand{\heading}[3]{\clearpage\pdfbookmark[0]{#2}{#1}\hypertarget{section-#1}{}\label{p-#1}%
   {\color{accent}\caps{#3}\par}\vspace{2pt}%
   {\color{ink}\fontsize{21.6}{25.2}\selectfont\bfseries #2\par}\vspace{3pt}}
\newcommand{\sub}[1]{\par\addvspace{10pt}{\sffamily\bfseries\fontsize{13}{15.5}\selectfont\color{blue}#1\par}\nobreak\vspace{-1pt}}
\newcommand{\entry}[2]{\par\noindent\hangindent=23pt\hangafter=1%
   \makebox[23pt][l]{\sffamily\bfseries\color{accent}#1}#2\par}
\newcommand{\bottomnote}[1]{\par\vfill\noindent{\color{line}\rule{\linewidth}{.52pt}}\par\nobreak\vspace{-2.7pt}%
   {\smalltype\color{slate}#1\par}}
\newcommand{\keyline}[1]{\par\addvspace{7pt}\begingroup\setlength{\fboxsep}{10pt}%
  \noindent\colorbox{wash}{\parbox{\dimexpr\linewidth-2\fboxsep\relax}{\color{ink}\fontsize{11.1}{14.6}\selectfont #1}}\par\endgroup\addvspace{7pt}}
\newcommand{\tr}{\operatorname{Tr}}
\newcommand{\id}{\mathrm{id}}
\newcommand{\R}{\mathbb R}
\newcommand{\MM}{\mathcal M}
\newcommand{\pauli}{\{I,X,Y,Z\}}
\newcommand{\realD}{\dim_{\R}V_N}
\newcommand{\sep}{\enspace{\color{line}\textbar}\enspace}
\renewcommand{\headrule}{\hbox to\headwidth{\color{line}\leaders\hrule height .45pt\hfill}}
\AtBeginDocument{\color{ink}\setlength{\abovedisplayskip}{6pt}\setlength{\belowdisplayskip}{6pt}%
\setlength{\abovedisplayshortskip}{3pt}\setlength{\belowdisplayshortskip}{4pt}}
\newcommand{\paper}[2]{\href{https://hexagonmath.org/#1}{#2}}
\newcommand{\art}[2]{\href{https://arxiv.org/abs/#1}{#2}}
\newcommand{\journal}[2]{\href{https://doi.org/#1}{#2}}
\newcommand{\pg}[2]{\hyperlink{section-#1}{#2}}
\newcommand{\atpage}[1]{\pg{#1}{p.~\pageref*{p-#1}}}
\newcommand{\refn}[1]{\hyperlink{ref-#1}{[#1]}}
\newcommand{\src}[2]{\par\noindent\hangindent=23pt\hangafter=1%
\makebox[23pt][l]{\hypertarget{ref-#1}{\sffamily\bfseries\color{accent}[#1]}}#2\par}
\title{Reconstructing Quantum Theory from Physical Operations}
\author{Yangcheng Li}
\date{2 January 2027}
\renewenvironment{abstract}{\par\noindent\textbf{Abstract.}\enspace\ignorespaces}{\par}
\begin{document}
\pdfbookmark[0]{The question behind the project}{opening}
{\fontsize{28.5}{31.2}\selectfont\bfseries Reconstructing Quantum Theory\\from Physical Operations\par}
{\sffamily\bfseries\fontsize{12.4}{15.4}\selectfont\color{blue}From operational postulates to the physics of the apparatus\par}
\vspace{0pt}
{\sffamily\bfseries\fontsize{12.3}{14.6}\selectfont Yangcheng Li\par}
\vspace{-4.5pt}
{\sffamily\fontsize{10}{12}\selectfont\color{slate}School of Mathematical Sciences, South China Normal University\enspace$\cdot$\enspace\email\par}
\vspace{3pt}

\begin{abstract}
When can we trust the description of a device calibrated in isolation once it is part of a larger experiment? This article introduces a program to reconstruct finite-dimensional complex quantum theory. In a finite causal framework, three postulates suffice for exact reconstruction. They require local equivalence of channels, the existence of purifications and conversion between purifications on two copies by an ordinary channel on the second copy. I then ask which physical properties imply these postulates. Under explicit hypotheses, conservation of energy for overlapping interactions determines the state space of a single carrier. Extending the argument to detectors gives conditions for local tomography. Counterexamples show why even a perfect swap can leave hidden records. The central open problem is to derive the required preparation, measurement and control properties from a common physical model.
\end{abstract}

\sub{Two ways to erase a qubit}
One device keeps a qubit $A$, applies a uniformly random Pauli operation and forgets the choice. Another discards the qubit and supplies a fresh one in the state $I/2$. Both return $I/2$ on every input. Can a sender who kept a correlated reference $R$ tell which device ran?
\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth, every node/.style={font=\smalltype,inner sep=1pt}]
  \node[anchor=east] at (1.65,0) {$\rho_{AR}$};
  \draw[slate,line width=.7pt] (1.82,0) -- (2.52,0);
  \fill[slate] (2.52,0) circle(1.55pt);
  \foreach \yy/\lab/\txt in {.57/Keep/Randomize the carrier, -.57/Replace/Prepare a fresh qubit}{
    \draw[slate,line width=.7pt,->] (2.52,0) |- (3.18,\yy);
    \node[anchor=west,text=blue,font=\smalltype\bfseries] at (3.35,\yy){\lab};
    \node[anchor=west] at (5.02,\yy){\txt};
    \draw[slate,line width=.7pt,->] (9.05,\yy) -- (10.04,\yy);
    \node[anchor=west,font=\normalsize] at (10.31,\yy){$\frac{I_A}{2}\otimes\rho_R$};}
  \node[anchor=west,text=slate] at (0.45,1.18){Input};
  \node[anchor=west,text=slate] at (3.35,1.18){Alternative procedures on $A$};
  \node[anchor=west,text=slate] at (10.31,1.18){Joint output};
  \draw[line,line width=.45pt] (.45,.94) -- (14.0,.94);
\end{tikzpicture}
\end{center}
\vspace{-6pt}
In complex quantum theory the answer is no. Write $\rho_R=\tr_A\rho_{AR}$ for the state of the reference. Expand the input in the Pauli basis on $A$. Averaging over conjugations cancels the three traceless terms. The identity term is exactly what replacement leaves behind.
\[
 \frac14\sum_{P\in\pauli}(P\otimes I_R)\rho_{AR}(P^\dagger\otimes I_R)
       =\frac{I_A}{2}\otimes\tr_A\rho_{AR}.
\]
Writing $P\otimes I_R$ already tells us how the operation acts in the presence of the reference. What justifies that rule? In a model described on \atpage{exchange}, both procedures still pass every isolated test. A joint test tells them apart with certainty.

\sub{Why the apparatus matters}
The reference and the detector are themselves physical systems. If we assume the quantum composition rule for them, we risk building the desired conclusion into the experiment. Can the same interactions account for the eraser, the reference and the detector?

\bottomnote{\textbf{Quick guide}\enspace \pg{status}{Progress, p.~2}\sep\pg{prior}{Earlier work, p.~4}\sep\pg{rates}{Physical derivation, pp.~12--14}\sep\pg{frontier}{Open problems, pp.~18--20}.\\[2pt]
This article introduces \href{\site}{\textit{Quantum Reconstruction from Operational Principles}}, edition 137. Links to numbered results open the corresponding pages of the collected manuscript.}

\heading{status}{How far has the project come?}{01\quad THE PRESENT POSITION}
\keyline{\textbf{What we know.} Under explicit assumptions about interactions and controls, one can derive all three postulates of the exact reconstruction. The unresolved question is how the constituents of a laboratory give rise to these properties, especially for inputs correlated with systems the experimenter cannot access.}

\sub{What has been explained?}
A reconstruction identifies rules sufficient for quantum theory. Which of those rules can we trace to the behavior of actual devices?

\entry{1}{\textbf{What states can one carrier have?} The way a carrier responds to its neighbor constrains the geometry of its state space. Under the conditions on \atpage{rates}, conservation of energy when two interactions share a carrier supplies the remaining test. Complex density matrices then follow for a single carrier.}
\entry{2}{\textbf{What can a collection of carriers remember?} A joint record can elude every product measurement. When the interactions obey certain constraints on local rates of change, a pointer built from them cannot reveal that record. If these detectors can register every physical outcome, no observable difference is missing. This is the step to local tomography (\atpage{detector}).}
\entry{3}{\textbf{Which operations can a device realize?} Some mathematically allowed operations may lie beyond the exact reach of the controls. Under further control hypotheses the full set of finite quantum instruments follows. One missing gate illustrates the distinction (\atpage{control}).}

\sub{Where the derivation stops}
\begingroup\smalltype
\renewcommand{\arraystretch}{1.14}
\begin{tabularx}{\linewidth}{@{}>{\bfseries\raggedright\arraybackslash}p{.20\linewidth}>{\raggedright\arraybackslash}X>{\raggedright\arraybackslash}X@{}}
\toprule
Physical question & \textbf{What the theorems give} & \textbf{What remains to explain}\\
\midrule
Joint states & Conditions that force local tomography on every finite register. & Why the permitted couplings of a meter obey those conditions.\\[4pt]
Purification & In the full complex state spaces a copy suffices to purify a state. & Why the allowed sources provide the required joint preparations.\\[4pt]
Exact control & Criteria for obtaining all finite instruments at their stated probabilities. & Which controls and records a specified material can actually produce.\\
\bottomrule
\end{tabularx}\par\endgroup

One route gives all three results. \thm{1348}{77.2} uses a single interaction with specified response and curvature tests, continuous semigroup evolution beside a third carrier and two settings that return unchanged and uncorrelated. The carrier must generate all system types. At arbitrarily large widths, preparations built from independent carriers using that interaction, permutations and discard must span the full state space. What gives these preparations such reach?

\bottomnote{\textbf{How to read the claims}\enspace The results below are mathematical implications and counterexamples in a finite causal framework. A test specifies conditions on probabilities and dynamics. The article reports no experimental validation. Each route has its own assumptions.}

\heading{purpose}{What must a reconstruction explain?}{02\quad MOTIVATION}
An ordinary quantum calculation starts with a density matrix $\rho$, an effect $E$ representing an outcome, and the probability $\tr(\rho E)$. A second system brings in a tensor product. A measuring device brings in a family of maps describing both the classical outcome and the state left for the next experiment.

These rules answer three different questions. What can one system do? What new information can two systems carry together? What transformations of that information can a laboratory implement? Even a complete answer to the first question can leave the other two open.

Why revisit rules that work so well? Suppose a laboratory replaces a component with another that has the same specifications. A rule for composition is what turns those specifications into a guarantee about the next experiment. A reconstruction should tell us which tests justify the guarantee and what kind of failure the remaining tests could miss.

\sub{A missing probability that no amount of local data can recover}
Two laboratories share many identically prepared pairs. Each measures its half of every pair, and then they compare records. For every choice of local measurements they learn all \emph{joint} probabilities, including correlations. If such tables determine every joint state, the theory has \emph{local tomography}. Knowing each marginal separately is much weaker.

A familiar example shows why this is a physical restriction \refn{8}. In quantum theory over the reals, a two-level system has a three-dimensional space of real symmetric matrices. Two such systems have a ten-dimensional space of symmetric $4\times4$ matrices, while the products of local matrices span only nine dimensions. To see how the tenth can affect an experiment, set
\[
 J=\begin{pmatrix}0&-1\\1&0\end{pmatrix},\qquad
 H=J\otimes J,\qquad \rho_\pm=\tfrac14(I_4\pm H).
\]
Although $J$ is antisymmetric, $H$ is symmetric, has trace zero and satisfies $H^2=I_4$. Thus $\rho_+$ and $\rho_-$ are states. For real symmetric local effects $E,F$ we have
\[
 \tr\big[(E\otimes F)(\rho_+-\rho_-)\big]
       =\tfrac12\tr(EJ)\tr(FJ)=0 .
\]
Yet the joint projection $(I_4+H)/2$ has probability one on $\rho_+$ and zero on $\rho_-$. Any prediction based on the shared table has to assign the same probability $q$ to this outcome in both preparations. Its worst absolute error is $\max\{q,1-q\}\geq 1/2$. Increasing the number of trials cannot reduce this error. A new kind of measurement can eliminate it in a single trial.

\sub{Which assumption can close the gap?}
In the real example a single system already differs from a complex qubit. Suppose instead that each site agrees with a complex qubit, two sites can exchange places exactly, and local detectors can reveal any difference after suitable processing. Could a record still escape all product tests? The model on \atpage{exchange} meets all three conditions and hides just such a record.

\bottomnote{\textbf{Scope}\enspace The project begins with finite-dimensional causal theories of preparations, transformations and outcomes. It seeks to explain the complex state spaces, composition and measurement rules within that setting. The choice of a Hamiltonian for a particular material and the passage to quantum field theory are separate problems.}

\heading{prior}{Where the project enters the literature}{03\quad COMPARISON WITH EARLIER WORK}
Several reconstructions already recover the complex quantum formalism. The distinction that matters here is which facts about joint systems and physical devices enter the hypotheses, and which facts the proof must supply.

\sub{How much is known about a composite at the start?}
Hardy's Axiom~4 \refn{1} makes the number of independent state parameters multiplicative. If each copy requires $m$ real coordinates including normalization, the joint description of $N$ copies uses $m^N$. Masanes and M\"uller \refn{2} impose local tomography as Requirement~2. Chiribella, D'Ariano and Perinotti \refn{4} use local distinguishability as Axiom~4. Each assumption excludes the extra coordinate on \atpage{purpose}.

De la Torre, Masanes, Short and M\"uller (\refn{7}, Theorem~2) recover the global quantum structure of identical qubits from continuous reversible interaction under their local and tomographic assumptions. I also use dynamics to constrain the theory, but I allow the dimension of the joint state space to vary. How large would it have to be if even one coordinate escaped all product measurements?

\sub{Which part of the quantum formalism is being recovered?}
Barnum, M\"uller and Ududec \refn{6} derive complex single-system state spaces using single-system postulates including observability of energy. This makes it natural to separate the choice of complex matrices at one site from the problem of composing many copies. In the project a response experiment selects the single-site geometry. A separate argument is needed even for two sites.

There is also a difference between finding quantum systems \emph{inside} a theory and characterizing the whole state space of a specified carrier. Streltsov \refn{11} obtains an encoded quantum subtheory from an exact network correlation, information causality and closure of deterministic channels under operational limits, without assuming local tomography. Here the question is whether any additional states or records can survive on the full registers built from the carrier under study.

\sub{What could still be missing from an observed description?}
Hardy and Wootters \refn{8} study the extent to which pair measurements suffice in real quantum theory. Barnum, Graydon and Wilce \refn{9} construct a description that identifies locally indistinguishable states and retains processes respecting that identification. Erba and Perinotti \refn{10} exhibit alternative composition rules with the same Bell-type correlations as quantum theory.

I keep two states distinct whenever any physical experiment distinguishes them. This leads to a quantitative question. If product measurements miss even one distinction, what price must the theory pay as more systems are added? Under the hypotheses on \atpage{contact}, the answer on \atpage{growth} rules out a whole range of growth rates for the number of state parameters.

\bottomnote{\textbf{A second comparison}\enspace Purification plays a different role. The next page compares the direction of implication in \refn{3}, \refn{4} and \refn{5} with \thm{20}{1.2}. The later physical arguments use different premises. In several of them local equivalence becomes a conclusion.}

\heading{purification}{Can reversibility be a conclusion?}{04\quad PURIFICATION}
A mixed state can be the marginal of a pure state on a larger system. Such a pure extension is called a \emph{purification}. For instance, either half of the pure Bell state $(|00\rangle+|11\rangle)/\sqrt2$ has state $I/2$. How can a laboratory holding the other half change one purification into another?

\sub{Reversing an earlier implication}
Chiribella, D'Ariano and Perinotti \refn{3} assume uniqueness up to a reversible operation on a common purifying system. Their Lemma~21 derives conversion by an ordinary channel even when the auxiliary systems differ. Nakahira \refn{5} derives the full theory from local equivalence and purification with reversible comparison. One version uses a single operationally equivalent auxiliary for all states of each system. With local equivalence and exact existence retained, can ordinary conversion supply reversibility?

A channel converting one prescribed state into another may forget everything else. Resetting the second qubit to $|1\rangle$ takes $|00\rangle$ to $|01\rangle$. Resetting it to $|0\rangle$ converts back. Neither reset is invertible on arbitrary inputs.

\sub{The assumptions of the exact theorem}
In the \bk{19}{finite causal framework}, states form compact convex bases. Outcomes separate states, discard is unique and multiplicative, and finite circuits allow swaps, randomization, conditioning and coarse-graining. A pair of perfectly distinguishable states supplies classical flags. The following clauses apply to \emph{every} system, including composites.

\entry{L}{\textbf{Local equivalence.} Channels agreeing on all isolated inputs agree beside every reference. In this framework L already implies local tomography (\atpage{bridge}).}
\entry{E}{\textbf{Exact existence.} Each state has a purification. Its auxiliary may depend on the state.}
\entry{C}{\textbf{Ordinary comparison.} For each ordered pair of pure states $\Psi,\Phi$ on $XX$ with the same first marginal, there exists a channel $T$ on the second $X$ with $\Phi=(\id_X\otimes T)\Psi$.}

\keyline{\textbf{Theorem 1.2.} Together these clauses characterize finite-dimensional complex quantum theory on the given systems, with compatible tensor products, all completely positive trace-nonincreasing events and every finite instrument at its prescribed probabilities. Reversible comparison follows on any common auxiliary. \hfill\bk{20}{Statement}\sep\bk{37}{Proof}}

\sub{Why comparison on copies reaches further}
For purifications of the same state on $AB$ and $AC$, append pure states to place both on two copies of $X=ABC$, keeping the same first marginal. Compare them and discard the extra outputs. This use of composite $X$ turns the copy test into a conversion from $B$ to $C$. The resulting freedom to prepare extensions supplies physical filters that move between interior states up to scale.

\bottomnote{\textbf{Proof and attribution}\enspace
\bk{24}{Lemmas~2.1--2.2} give padding and steering. \bk{29}{Theorems~3.7} and \bk{30}{4.1} use homogeneity and one tensor square to obtain complex matrix blocks. The remaining argument selects a single block and uses the identification strategy of \refn{5}. The weaker demand is on the converting channel. The final class of theories is the same. See \bk{50}{Section~10}.}

\heading{devices}{What does it mean to build a measurement?}{05\quad EXACTNESS AND RESOURCES}
Measure a qubit in the computational basis, or flip a fair coin to decide whether to apply $Z$. Discard the classical record in either case. The two procedures induce the same channel. For $P_i=|i\rangle\langle i|$,
\[
       P_0\rho P_0+P_1\rho P_1=\tfrac12(\rho+Z\rho Z).
\]
On input $|0\rangle$, the measurement label is always zero. The coin still gives two equally likely answers. A theory that recovers only the averaged channel leaves the experimental record undetermined.

A quantum \emph{instrument} is a finite family of completely positive maps $(\MM_i)$ with trace-preserving sum. The probability of $i$ is $\tr\MM_i(\rho)$ and its conditional output is $\MM_i(\rho)/\tr\MM_i(\rho)$ when this probability is positive. One apparatus must realize the whole family together, including on correlated inputs. In \thm{20}{1.2} this step uses a single preparation with distinguishable flags for all the branches (\bk{37}{Proposition~5.3}).

\sub{Where taking a limit can change the answer}
Replace exact existence E by density of purifiable marginals on every system. The disk examples of \thm{51}{11.1} satisfy L and C, yet only countably many mixed states of the disk have purifications. Comparison at equal marginals gives no comparison between two slightly different marginals.

Keep L and density. Now require reversible operations to take any pure state arbitrarily close to any other on each system. This recovers complex state spaces, tensor products and exact purification on copies. For every $0<p<1$, one can realize $p\MM_i$ for all $i$ with a common failure outcome. Conditional on success the statistics and outputs are exact. Sending $p$ to one gives approximation. Adding C gives exact implementation (\bk{211}{Theorems~24.6}, \bk{215}{24.8} and \bk{494}{pp.~494--495}).

\sub{How much hardware does exact transmission take?}
Assume compatible complex systems, arbitrary joint preparations, all finite destructive measurements, routing, discard and classical control. The output must be an untouched register in a prepared bank. Port-based teleportation \refn{12} lets the receiver select a port. Here another measurement may consume rejected ports to help choose among the survivors. Two rounds then suffice for every finite instrument (\thm{540}{51.1}).

\begin{center}
\renewcommand{\arraystretch}{1.14}
\begin{tabular*}{.98\linewidth}{@{\extracolsep{\fill}}lcccc@{}}
\toprule
\textbf{Allowed rounds} & $1$ & $2$ & $3$ & $4$ or more\\
\midrule
Minimum qubit output ports & No finite bank & $7$ & $6$ & $5$\\
\bottomrule
\end{tabular*}
\end{center}
\vspace{-6pt}
The table concerns exact transmission of a consumed qubit, preserving correlations with every reference. Only registers eligible for return count as ports.

\bottomnote{\textbf{Sharp bounds}\enspace \bk{545}{Theorems~51.6}, \bk{565}{53.1} and \bk{571}{53.7}. A three-level input requires at least eleven ports, and five rounds suffice to attain that minimum. For $d\geq4$ the minimum and the depth needed to attain it are open in \bk{2101}{Problem~10}.}

\heading{exchange}{What can a perfect swap leave hidden?}{06\quad A COUNTEREXAMPLE}
We now leave local equivalence and purification open. Put a visible qubit at each site and a record qubit on each unordered pair of sites. Inserting a fresh site sets each new pair record to $|0\rangle$. An operation on a visible qubit acts on that qubit alone. A joint measurement can read a pair record.

\sub{The erasers revisited}
Prepare two sites with their shared record set to $|1\rangle$. Apply either eraser from p.~1 to the first site. The complete table of product probabilities is identical in both trials. Now test the shared record.

\begin{center}
\renewcommand{\arraystretch}{1.21}
\begin{tabular*}{.98\linewidth}{@{\extracolsep{\fill}}lcc@{}}
\toprule
\textbf{Procedure} & \textbf{First qubit} & \textbf{Probability of record 1}\\
\midrule
Randomize the retained qubit & $I/2$ & $1$\\
Replace the entire site & $I/2$ & $0$\\
\bottomrule
\end{tabular*}
\end{center}
\vspace{-5pt}
The \bk{1073}{shared record} escapes product measurements. An interaction followed by local detection can reveal it. It also permits a continuous physical swap that transports the records connecting the active sites to idle ones. Exchanging the two visible outputs alone would leave these records behind.

\sub{The constraint imposed by consistency}
A record rule for one pair must still work when a third system is added and one of the original systems is discarded. \thm{1072}{69.294} achieves this with an additional register representing permutations. With $N$ sites the real dimension of the state span is
\[
        D_N=4^N\,4^{\binom N2}\,N! .
\]
The factors count the visible qubits, the pair records and the permutation algebra. For two sites $D_2=128$. Product measurements see just $4^2=16$ independent coordinates.

The same \bk{1074}{interaction} performs a full swap at time $\pi/2$ for every number of idle sites, with generator Hamiltonian of norm at most eight in the model's units. At time $\pi/4$ it gives record $1$ with probability $1/8$ on an independently prepared pair. The record can thus be created during the motion even though a later endpoint is an exact exchange.

\keyline{\textbf{What this rules out.} Even a bounded interaction that exchanges qubits and transports all their correlations can coexist with a failure of local tomography. Two ways forward are to examine the motion between the endpoints and to bound the number of records that larger registers can carry.}

\bottomnote{\textbf{Nature of the example}\enspace This is a mathematical countermodel to an implication. It makes no claim that ordinary physical qubits carry such records. Its independent product of two pure elementary states is mixed. For a model that preserves purity under independent preparation, see \atpage{tests}.}

\heading{bridge}{From a hidden state to a pair of devices}{07\quad WHY THE TWO QUESTIONS ARE CONNECTED}
Local tomography concerns preparations. Local equivalence L concerns channels. The erasers suggest a connection between them. Does every failure of tomography lead to a pair of devices that pass all isolated tests and disagree in a larger experiment?

\keyline{\textbf{Yes, in the framework of \atpage{purification}.} The construction below works with any two joint states that agree on all product tests but differ on a joint test. It needs neither purification nor the ability to perform arbitrary mathematically allowed measurements.}

\sub{Turn a linear identity into physical randomization}
Choose a basis of normalized states $\rho_0,\ldots,\rho_{n-1}$ for the real state span of $A$. Let $f_i$ be the dual coordinate functionals and let $u$ be discard, so that $u(\rho_i)=1$. On isolated inputs the identity map has the expansion
\[
           \id_A=\rho_0 u+\sum_{i>0}(\rho_i-\rho_0)f_i .
\]
Here $\rho e$ means measuring the outcome $e$ and preparing $\rho$ on that branch. Since physical tests separate states, their binary outcomes span the dual. Fix an expansion of each $f_i$ for $i>0$ in these outcomes. For each such outcome use
\[
  (\rho_i-\rho_0)e=\big[\rho_i e+\rho_0(u-e)\big]-\rho_0 u.
\]
The two terms on the right are physical channels that measure and then prepare. We have therefore written the isolated identity as an affine combination $S=\sum_j a_j T_j$ of such channels, with $\sum_j a_j=1$. Some $a_j$ may be negative.

Move the negative terms to the other side. With $s=\sum_{a_j<0}|a_j|$, the two devices
\[
      U=\frac{\id_A+\sum_{a_j<0}|a_j|T_j}{1+s},
       \qquad V=\frac{\sum_{a_j>0}a_jT_j}{1+s}
\]
are ordinary randomized channels. They agree on every isolated input.

\sub{Let a reference distinguish the devices}
Let $w=z-z'$ be the difference of the two joint states on $AB$. Conditioning on any local outcome on $A$ gives the same subnormalized state on $B$ in the two cases, since every subsequent local test agrees. Thus each $T_j$ acting on $A$ annihilates $w$. Leaving $A$ untouched preserves $w$. Consequently
\[
         (U\otimes\id_B)w-(V\otimes\id_B)w=\frac{w}{1+s}\ne0.
\]
On $z$ or $z^\prime$ some test therefore gives different probabilities for the two devices. Conversely, if product tests determine all states, independent preparations span the joint space. Channels agreeing on isolated states then agree on that span by linearity. This explains why the second part of the project must account for a premise of the first.

\bottomnote{\textbf{Meaning of the notation}\enspace Here $\otimes$ between devices denotes running them in parallel. No tensor product rule for joint state spaces has been assumed. The argument reformulates the \bk{20}{proof on p.~20 of the monograph}. See also the local equivalence argument of Nakahira \refn{5}.}

\heading{contact}{When is the visible description complete?}{08\quad RECONSTRUCTION FROM INTERACTIONS}
Let $A$ be a nontrivial elementary system and $V_N$ the real span of states on $N$ copies. Independent preparation gives a linear insertion $i_N$ from $V_1^{\otimes N}$ to $V_N$. The table of product probabilities gives a map $\pi_N$ in the other direction. Local tests span the local dual, so
\[
   \pi_N i_N=I,\qquad
   V_N=i_N(V_1^{\otimes N})\oplus\ker\pi_N.
\]
This is a splitting of vector spaces. Its two terms need not separately describe physical states. Local tomography asks whether the second summand vanishes for every $N$.

\sub{A test that determines the elementary state space}
Let $T_t$ be a continuous channel semigroup from the identity, onto the isolated pair state space. Prepare one site as a setting and measure initial rates on the other. Reverse the roles. On state differences at least one family of rates must vary with the setting, and the two families must have no common nonzero proper invariant real subspace.

Choose bases of local states and outcome functionals. Form the probability matrix $C_t$ with product inputs as columns and product outcomes as rows. Set
\[
                   \ell(t)=\log|\det(C_t C_0^{-1})|.
\]
\thm{1347}{77.1} gives $\ell''(0)\leq0$. Equality forces the single-site state space to be affinely equivalent to complex density matrices of some size $d\ge2$. In what follows, \emph{calibrated interaction} includes the preceding conditions and this equality. The model on \atpage{exchange} passes this test.

\sub{One stationary input can settle the question}
Assume now that the calibrated interaction acts reversibly wherever placed on every finite register. Elementary circuits must separate states. They can use interactions, permutations, fresh independent sites, one-site operations, discards, classical control and local readings. Also require a path implementing full physical exchange as specified below.

\keyline{\textbf{Theorem 103.1.} Prepare two independent copies of $I/d$ and call their full joint state $\theta$. Under these hypotheses,
\[
     T_t\theta=\theta\ \text{for every }t\ge0
     \quad\Longleftrightarrow\quad
     \text{local tomography on every finite power.}
\]
In this case the state cones are complex quantum cones and all finite instruments are available in normalized closure. \hfill\bk{1783}{Statement and proof}}

Zero initial change in product probabilities can hide motion in $\ker\pi_2$, as on \atpage{exchange}. Stationarity here concerns the full pair. \emph{Normalized closure} means that a sequence of physical tests approximates all branches together at their specified weights on each fixed finite extension.

\bottomnote{\textbf{Exchange assumption for pp.~9--10}\enspace A single continuous path to structural swap from the identity has forward channel propagators on all finite extensions. Require uniformly bounded angular length or a finite-dimensional simultaneous real span of products of path maps across extensions. The swap can use a device other than $T_t$. See \bk{8}{pp.~8--9} and \atpage{tests}.}

\heading{growth}{How expensive is a failure of tomography?}{09\quad THE DIMENSION GAP}
The model on \atpage{exchange} pays for a record on every pair of sites. Could one do better? In particular, could a theory duplicate all the ordinary local data and retain only a small amount of additional information as the register grows?

Keep the calibrated interaction, reversible placements, elementary readout and exchange conditions on \atpage{contact}. Write $D_N=\realD$ and define the lower growth exponent
\[
                  \gamma=\liminf_{N\to\infty}\frac{\log D_N}{N\log N}.
\]
An exponential $c^N$ contributes zero. Each factor of $N!$ contributes one. Local tomography gives $D_N=d^{2N}$ since Hermitian matrices of order $d$ have real dimension $d^2$.

\keyline{\textbf{Theorem 158.7.} If local tomography fails, then
\[
           \log D_N \ \geq\ \tfrac83 N\log N-O(N).
\]
Hence, under the hypotheses on \atpage{contact},
\[
 \text{local tomography on all powers}
       \quad\Longleftrightarrow\quad \gamma<8/3
       \quad\Longleftrightarrow\quad \gamma=0 .
\]
\hfill\bk{2018}{Statement and proof}}

\sub{Why this is useful}
Suppose an independent estimate gave only $D_N\leq c^N(N!)^2$ for some fixed $c>0$. That would allow vastly more parameters than $d^{2N}$. Yet $\gamma\leq2$, so the theorem would force the exact equality $D_N=d^{2N}$ for all $N$. The resulting quantum instruments are in normalized closure. Exact attainment is a separate step.

The assumptions are essential. For $N$ real two-level systems as on \atpage{purpose}, $D_N=2^N(2^N+1)/2$ and $\gamma=0$ despite failure of tomography. Their single-site disk cannot satisfy the calibration on \atpage{contact}. Exponential growth alone would therefore give a false test.

\sub{Why eight thirds appears}
Under a hypothetical failure at finite exponent, a minimal detecting experiment loses its signal on deletion of any required site. Repeating the experiment and changing the connections gives a matrix of responses. Selected coefficients vanish on mismatched connections and survive on matching ones. The rank gives a lower bound on the dimension. One witness gives $5/2$ (\thm{2011}{158.1}). Two complementary witnesses give $8/3$. In the smallest uncompressed case, $N=3n$ and the count is
\[
 B_n=\left(\frac{n!(2n)!}{2^n}\right)^2(n!)^2,\qquad
 \log B_n=8n\log n+O(n)=\tfrac83 N\log N+O(N).
\]
\bottomnote{\textbf{What remains open}\enspace At $n=2$ this is a rank bound of $576$ in one case of the proof (\bk{2019}{p.~2019}). The complete estimate includes other ways to connect the sites. \thm{2069}{158.39} sharpens lower-order terms. The countermodel on \atpage{exchange} has $\gamma=\infty$. Under the hypotheses on \atpage{contact}, failure at any finite exponent, including $8/3$, remains \bk{2106}{open}.}

\heading{energy}{Can conservation laws do more of the work?}{10\quad ENERGY AND REPLACEMENT}
An independent route to reconstruction starts with a collision. A signal meets a device set to a sharp energy. The laboratory keeps the signal and supplies a fresh device after each collision. If both port energies are conserved, must the signal retain all its coherence?

\sub{A record that energy measurements miss}
\bk{1390}{Proposition~79.7} gives a counterexample. The ports have energies $(I-Z)/2$ and $I-X$, with gaps one and two. On each fresh pair an independent fair sign $\sigma=\pm1$ selects
\[
             H_\sigma=(1+\kappa\sigma)Z\otimes X,\qquad 0<\kappa<1.
\]
Both energies commute with $H_\sigma$. Put the second port in an $X$ eigenstate. On the first qubit the two possible rotations give different phases to its off-diagonal entry. Averaging and repeating $m$ independent collisions of duration $t$ gives
\[
          |\rho_{01}^{(m)}|=|\cos(2\kappa t)|^m|\rho_{01}^{(0)}|.
\]
Whenever $|\cos(2\kappa t)|<1$, repeated collisions suppress coherence while every sharp energy pair stays fixed. The missing phase information is in correlations with the signs.

\sub{A physical test of replacement}
Return to the isolated interaction and varying irreducible marginal responses of \atpage{contact}. This time we leave the curvature $\ell''(0)$ open. \thm{1385}{79.1} imposes two experiments.

\entry{1}{\textbf{Energy.} Each port has a finite energy test with a unique certain state for each outcome. A strictly positive mixture of these states gives the one-site center on each port. All pair energy sums are distinct. At times tending to zero, each sharp pair preserves its mean total energy and one full-support mixture has nonincreasing second moment. The weighted sum of conditional variances must then vanish. No transition on the sharp grid is possible.}
\entry{2}{\textbf{Replacement.} A reversible coupling to a pure flag realizes two branches, identity and physical swap of the device with a fresh copy, with fixed positive probabilities even beside a correlated signal. On matched sharp inputs of either family a second test certifies return of the flag to its unique zero-energy state. All auxiliary registers are included or returned.}

Now suppose a device has a sharp marginal $b$ and may be correlated with the signal. Add a fresh copy in $b$. By causality the flag sees the matched pair. Its returned state is pure, so conditioning on any joint test leaves it unchanged. Hence the two routes give identical conditional statistics. Discarding the spare equates the original state with the independent preparation of the signal marginal and $b$ (\bk{1386}{Lemma~79.2}).

A device at a sharp setting thus emerges in its original state, uncorrelated with the signal. At a fixed setting the induced signal dynamics preserve the distinguishability of every pair of inputs. The theorem then gives $\ell''(0)=0$, complex one-site geometry and stationarity of the independent central pair.

\bottomnote{\textbf{From a pair to all devices}\enspace Continuous semigroup placement with one idle site gives $\dim V_2=(\dim V_1)^2$. For the full theorem each type must also be a reversible factor of a power, with elementary preparations spanning at unbounded widths or elementary readout separating at every width. Then all finite instruments are physically realized. See \bk{1384}{pp.~1384--1387}.}

\heading{rates}{What can two interactions explain?}{11\quad FROM ENERGY TO COMPLEX STATES}
There is another way to obtain the zero curvature used on \atpage{contact}. A third particle lets us ask how the energy of one interaction changes when another acts on a shared particle. No switch between retaining and replacing a carrier is needed.

\sub{Three experiments on the same particles}
Retain the continuous semigroup, surjectivity on the isolated pair and the first marginal test of \atpage{contact}. Leave the curvature undetermined. Let $H,K$ be the mean energy functionals and $L,M$ the respective generators on the three particles. On input $z$, the first interaction gives initial velocity $Lz$ and energy derivative $HLz$.

\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm, every node/.style={inner sep=1pt}]
\foreach \x/\i/\txt in {0/1/First interaction,5.23/2/Second interaction,10.46/3/Both interactions}{
\begin{scope}[xshift=\x cm]
 \node[font=\smalltype\bfseries, text=slate] at (2,1.35) {\txt};
 \draw[line, dashed, line width=.7pt] (.63,.58)--(2,.58)--(3.37,.58);
 \ifnum\i=2\else
 \draw[blue,line width=1.7pt] (.63,.58)--(2,.58);
 \node[text=blue,font=\small] at (1.3,.95) {$H,L$};
 \fi
 \ifnum\i=1\else
 \draw[accent,line width=1.7pt] (2,.58)--(3.37,.58);
 \node[text=accent,font=\small] at (2.7,.95) {$K,M$};
 \fi
 \foreach \a/\b in {.63/2,2/1,3.37/3}{
 \node[draw=slate,fill=white,circle,minimum size=.51cm,font=\smalltype\bfseries] at (\a,.58){\b};}
 \ifnum\i=1\node[font=\small] at (2,-.06){$HL=0$};\fi
 \ifnum\i=2\node[font=\small] at (2,-.06){$KM=0$};\fi
 \ifnum\i=3\node[font=\small] at (2,-.06){$(H+K)(L+M)=0$};\fi
\end{scope}}
\end{tikzpicture}
\end{center}
\vspace{-6pt}
Assume that both energies and generators add when the two interactions are active together. Conservation of mean energy in each configuration then gives the three identities above. Subtracting the first two from the third leaves
\[
                              HM+KL=0 .
\]
In particular, $KLz$ is the initial rate of change of the second energy under the first interaction.

\sub{How this selects the complex field}
On every input, even a correlated one, require $H$ to be a linear combination of joint expectations of products of local scores. Each product uses the two outcomes of the same trial. In general $\mathbb E[fg]\ne\mathbb E[f]\,\mathbb E[g]$. Only this one energy must have such a representation.

Prepare particle 3 independently. Varying its state turns $K$ into a family of readings on particle 1. Together with the constant these must span the local dual. Repeat at particle 2 with a neighbor there.

Now $KL$ probes the local change at particle 1. In $HM$, particle 2 is untouched by the second interaction, so its score can be read first. Hence the initial product table on 1 and 2 suffices to compute $HM$. By the mixed identity it fixes $KL$ too. The spanning condition then fixes all local rates from that table.

\keyline{\textbf{\thm{1431}{81.1}.} The curvature $\ell''(0)$ vanishes. The elementary state space is affinely equivalent to the density matrices on $\mathbb C^d$. Here it suffices to test the mixed rates on independent inputs and to first order in a preliminary pulse of the first interaction. The next step uses the full identity on correlated inputs.}

\bottomnote{\textbf{Where the physics enters}\enspace Energy conservation alone guarantees neither additivity nor the form of $H$. If mounting both interactions changes a generator or adds an energy term, the corrections must be accounted for. See \bk{1432}{the proof and error formula} and \bk{1433}{the discussion of joint operation}.}

\heading{detector}{Can a detector see a hidden record?}{12\quad FROM A LOCAL RATE TO A JOINT MEASUREMENT}
Can a detector turn a distinction invisible to product measurements into a visible change in a pointer?

\sub{When product probabilities predict the pointer}
Assume the full mixed law on \atpage{rates}. For $r\ge2$, require placements of the calibrated interaction to form continuous channel semigroups through $r+1$ sites. Let $\pi_r$ give the product table on $r$ sites. Consider a reversible continuous detector motion with generator $N$. At each site choose observables such that any matrix commuting with them all is scalar. Require the initial rate of each such reading $a$ to depend only on the table, on all inputs.
\[
       \pi_r z=\pi_r z' \quad\Longrightarrow\quad a\pi_r Nz=a\pi_r Nz'.
\]
\thm{1462}{82.14} extends this property from the chosen currents to the whole table. Equal initial tables stay equal through the motion. For apparatus made of pair interactions, \thm{1435}{81.4} and \bk{1436}{Corollary~81.5} give a route using the calibrated currents of each bond.

At every finite width impose these hypotheses on the closed detector motion, retaining all auxiliaries. Assume each binary test can be registered this way with independent equipment and a finite pointer. Some sum of local pointer readings must have distinct conditional means $m_0,m_1$ independent of the input within each outcome. Its mean $\mu$ gives the probability $p$ of outcome 1,
\[
                         p=\frac{\mu-m_0}{m_1-m_0}.
\]
The input table fixes $\mu$ and hence $p$. Uniform approximation suffices if the mean error divided by $|m_1-m_0|$ tends to zero. Since binary tests separate states, local tomography follows (\bk{1467}{Corollary~82.17}). This gives compatible complex state spaces on all powers, purification on copies and all finite instruments in operational closure.

Under the readout assumptions of \bk{1436}{Corollary~81.5}, suppose $H=(f\otimes g)\pi_2$, where $f,g$ are signed means of binary tests, each attaining both $+1$ and $-1$. With the tests on two copies of this bond sharing a site (\thm{1433}{81.2}) this supplies the additional control for exact instruments (\bk{1436}{p.~1436}).

\sub{Why testing every pair can still miss a record}
In \bk{1466}{Proposition~82.16} each pair is an ordinary qubit pair, yet each triple has an extra sign $\sigma=\pm1$. Static assemblies conserve energy. Two states with identical qubit data and opposite signs agree on every product test. Yet a detector with the three-particle interaction
\[
                        H_\sigma=\sigma Z_1 Z_2 Z_3
\]
turns $|{+X}\rangle |0\rangle |0\rangle$ into a state with the first qubit along $+Y$ or $-Y$ after time $\pi/4$ in units with $\hbar=1$. A single reading reveals the sign. Its initial $Y$ slope is $2\sigma$, precisely the kind of dependence excluded by the current test.

\bottomnote{\textbf{The remaining assumption}\enspace One must account for a sufficiently rich set of detectors. The registration condition allows joint processing before a local reading. The test concerns what can be recorded \emph{after} that processing. What physical law ensures that the relevant detector motions, including any many-particle couplings, obey the required current equations?}

\heading{control}{Which postulates have we recovered?}{13\quad THE DIFFERENCE BETWEEN STATES AND CONTROL}
Suppose we have recovered full complex state spaces, compatible tensor products and instruments in normalized closure on all powers. Which assumptions of \atpage{purification} follow?

\sub{L and E follow from the recovered state spaces}
\textbf{Local equivalence L.} Independent preparations span the joint state space. Two channels agreeing on isolated inputs agree on each product and hence on all inputs with references. The argument on \atpage{bridge} shows how this inference can fail without that span.

\textbf{Purification E.} Write $\rho=\sum_j\lambda_j|j\rangle\langle j|$ in an eigenbasis. The full state space on two copies contains the pure state with vector
\[
                      |\Psi_\rho\rangle=\sum_j\sqrt{\lambda_j}\,|j\rangle|j\rangle .
\]
Discarding one copy gives $\rho$. This requires the full joint state space. A matrix description of product statistics alone would leave open whether this preparation is available and pure.

\sub{C asks for a physical channel}
Let $|\Omega\rangle=d^{-1/2}\sum_j|j\rangle|j\rangle$ on two copies of any system of Hilbert dimension $d$. For any unitary $U$, the vectors $|\Omega\rangle$ and $(I\otimes U)|\Omega\rangle$ give pure states with the same first marginal. By C an actual channel $T$ on the second copy compares them. Extend $T$ from Hermitian matrices by complex linearity. Matching the coefficient of $|i\rangle\langle j|$ on the first system gives
\[
                    T(|i\rangle\langle j|)=U|i\rangle\langle j|U^\dagger.
\]
The comparison therefore forces that particular channel. Conversely a unitary on the common auxiliary can match the two Schmidt families for any two purifications of the same state. Thus C on all squares is equivalent to exact availability of every unitary conjugation.

\keyline{\textbf{An explicit separation.} In \bk{1335}{Proposition~75.8}, allow all qubit-register preparations, partial swaps, permutations, discard, destructive computational-basis readouts and classical control. All finite instruments can be approached. No finite circuit implements the Hadamard conjugation exactly. Choose $U$ to be the Hadamard in the comparison above. L and E hold, yet C fails.}

\sub{What closes the gap in an exact theorem?}
The replacement route on \atpage{energy} gives exact control. Under the full reconstruction hypotheses of \bk{1747}{Theorem~100.2(2)} on \atpage{tests}, \thm{1756}{100.9} gives a criterion for exact instruments. Some power must admit two perfectly distinguishable states, and some finite family of volume-preserving pair channels must act jointly irreducibly on pair state differences.

\bottomnote{\textbf{Scope of this inference}\enspace The comparison uses actual channels. Convergence alone gives the comparison only in the limit. In the finite causal framework with classical flags, once L, E and exact C hold on the given systems, \thm{20}{1.2} yields all finite instruments.}

\heading{tests}{How far does a finite test reach?}{14\quad THE LIMITS OF CALIBRATION}
The argument on \atpage{energy} uses a device that exchanges a carrier \emph{with every correlation it carries}. We can check a claimed exchange with one reference, then two, then many. When have we checked enough? This is where a mathematical assumption becomes a physical problem.

\sub{A positive result with a specified range}
Take a nontrivial generating carrier $A$. Each type becomes a power of $A$ after adding a suitable complement and applying a reversible identification. Consider a continuous path of two-port channels from identity to the structural swap beside idle carriers, through a total of $N$ sites. At width $N$ every step maps the normalized state space onto itself. On the isolated pair assume that states with equal product tables retain equal tables at every intermediate time. The path then induces a motion of tables.

For each increment $P_N(t_j)P_N(t_{j-1})^{-1}$ of the path $P_N$, take the largest absolute principal argument of its eigenvalues. Sum over a partition and take the supremum over partitions to obtain $L_N$. Define $L_{\rm vis}$ likewise for the induced path of tables (\bk{1746}{Eq.~100.4}). If the first invisible direction occurs at width $k$ and $k+2\le N$, \thm{1747}{100.1} gives
\[
                     L_N\ \geq\ L_{\rm vis}+\pi\ \geq\ 2\pi.
\]
Thus a qualifying exchange with $L_8<2\pi$ certifies local separation through six sites. Such exchanges for arbitrarily large $N$ imply local tomography on all powers. The chosen exchange may depend on $N$. \thm{1747}{100.2} recovers compatible complex states and instruments in normalized closure under this unbounded family of short exchanges, independently of the curvature test on \atpage{contact}.

\sub{Why a cutoff cannot simply be removed}
For every finite test width $w\ge3$, \bk{738}{Proposition~69.8} constructs a theory whose visible circuits, including a controlled exchange, give ordinary quantum statistics through $w$ live wires. At a larger width the controlled device leaves behind a record which a physical swap would move. This example has a uniformly bounded direct exchange but loses purity of independent products.

\bk{1179}{Theorem~70.53} and \bk{1181}{Corollary~70.54} give a different family. Independent products of pure states stay pure. A hidden mode can first appear on a set of $k>w$ sites. The angular length required for a full exchange grows without bound. Both examples place the first discrepancy beyond a prescribed finite test.

\keyline{\textbf{The order of quantifiers matters.} For each cutoff one can choose a theory that passes up to that cutoff and fails later. This does not produce a single theory that passes at every finite width and fails at some finite width. A useful calibration theorem must say what controls the extrapolation.}

\bottomnote{\textbf{An experimental limitation}\enspace $L_N$ measures the whole path, including unseen directions. Timing a swap or measuring its endpoint does not determine this length. A physical bound on the strength of the interaction on extensions would give genuinely new information. See \bk{1745}{pp.~1745--1747} and \bk{2108}{Problem~15}.}

\heading{cost}{What can limited access rule out?}{15\quad THE PHYSICAL COST OF A HIDDEN RECORD}
If a controller can reach only a few sites directly, can it reproduce the statistics of a hidden record on a large register? The answer depends on the accuracy required.

\sub{A test with many possible pairings}
Use the hypotheses of \bk{1192}{Section~70.38}. One nontrivial carrier generates the types. Product tests separate pair states. One continuous swap path with forward channel propagators works on every extension. At unboundedly many sizes the span of independent preparations contains a globally pure state. No uniform exchange length is assumed.

If tomography first fails on $k$ sites, the proof finds two preparations indistinguishable on every proper sublist and a binary test with probabilities $p>q\geq0$ on the two. Prepare $m$ independent copies of the first state. Keep $k-1$ sites of each and swap the last with a fresh site at a port specified by a permutation $\sigma$. A reader tries to reassemble the copies using a permutation $\tau$. A correct pairing gives a hit with probability $p$. A mismatch gives $q$.

Each mismatched block has a pure marginal. This keeps hits independent even when mismatches share a source. With $f$ the number of matches, \bk{1192}{Lemma~70.62} gives
\[
     P_{\sigma\tau}=\Pr(\text{all hits})=p^f q^{m-f},
                 \qquad \operatorname{rank}P=m!.
\]
Take $q^0=1$ even if $q=0$. At $m=3$ each row contains one $p^3$, three $pq^2$ and two $q^3$.

\sub{The cost of exact and approximate statistics}
In \bk{1193}{Section~70.39} the controller receives $\sigma$ and the reader tests the exterior alone. Count in $r_m$ every exterior site the controller can touch directly, taking the union over times and settings. Bound the exterior site dimensions, interaction sizes and degree of the union graph. The common background, the variable control and their sum each generate contractions in the base norm.

Let $J$ bound the background strength per site and let $T_m$ be the total time, including rewiring. Let $\chi_m$ count terms in a common signed decomposition of the initial states across controller and exterior (\bk{1193}{Eq.~70.117}). Independent inputs $\omega_\sigma\otimes\rho_\tau$ allow $\chi_m=1$.

\keyline{\textbf{\thm{1196}{70.65} and \bk{1196}{Corollary~70.66}.} Exact reproduction of this table requires
\[
            r_m(1+JT_m)+\log\chi_m=\Omega(m\log m).
\]
If for every fixed block experiment the cost is $o(m\log m)$ along an unbounded sequence, the extra record is impossible. Local tomography and L follow.}

For $0<q<p\leq1$ and local bounds allowing qubits, the optimal cost for the full $m$-bit distribution, uniformly over both permutations at fixed total variation error $0<\varepsilon<1$, is only $\Theta(m)$ (\thm{1199}{70.67}). The exact rank bound therefore cannot be applied at fixed error.

\bottomnote{\textbf{Scope}\enspace This example assumes tensor coordinates for the microscopic exterior. Section~70.40 gives separate conditions using commutation and strength bounds. The cost concerns the output probabilities. Simulating them need not implement a swap on unknown inputs. See \bk{1197}{p.~1197} and \bk{2105}{Problem~12}.}

\heading{material}{Can a meter follow the same particle?}{16\quad A MICROSCOPIC QUESTION}
An actual exchange should transport the correlations of a carrier. In a model of three moving constituents on a line, even specifying which carrier has been followed takes work. After two constituents pass, a meter tied to the leftmost position and a meter tied to constituent 1 can be reading different objects.

\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,every node/.style={font=\smalltype,inner sep=1.5pt}]
\foreach \x/\a/\b/\t in {0/1/2/on the left,7.6/2/1/in the middle}{
\begin{scope}[xshift=\x cm]
 \draw[line,line width=.75pt] (.15,0)--(5.9,0);
 \foreach \pos/\lab in {1/\a,3/\b,5/3}{
  \ifnum\lab=1
   \node[circle, fill=blue,text=white,minimum size=7mm,font=\smalltype\bfseries] at (\pos,0){\lab};
   \draw[accent,->,line width=.85pt] (\pos,.88)--(\pos,.41);
   \node[anchor=south,text=accent,font=\smalltype\bfseries] at (\pos,.88){Meter};
  \else
   \node[circle,draw=slate,fill=white,minimum size=7mm,font=\smalltype\bfseries] at (\pos,0){\lab};
  \fi}
  \node[text=slate] at (3,-.66){Constituent 1 \t};
\end{scope}}
\end{tikzpicture}
\end{center}
\vspace{-9pt}
The numbers label material identities. The physical assumption is that the instrument follows the highlighted constituent. A rule for the motion of an isolated pair does not tell us what that instrument does near a three-particle encounter.

\sub{A reason why an extra response can be costly}
Remove the common translation of the three positions. The remaining two coordinates form a plane divided into regions of different order, with triple coincidence at the origin. Compare the same material reading in two regions. A discrepancy that persists on smaller and smaller scales requires the reading to change around each circuit of the origin.

On a square mesh let $Z_i$ be the local field, $b_i$ the reading and $O_{ij}$ an isometry between local frames. Require, even across changes of order, that
\[
  |b_i-b_j|\le L\|Z_i-O_{ij}Z_j\|,\qquad
  E\ge\kappa\sum_{\langle i,j\rangle}\|Z_i-O_{ij}Z_j\|^2,\quad \kappa>0 .
\]
On each square of radius $j$ mesh steps let $\delta_j$ be the difference of mean readings on two nonempty subsets of its perimeter. Apply Cauchy--Schwarz along the $8j$ edges, average and sum over the disjoint perimeters to obtain
\[
            \sum_{j=1}^{N}\frac{|\delta_j|^2}{j}
                      \leq \frac{8 L^2 E}{\kappa}.
\]
If $|\delta_j|\ge c>0$ throughout, the left side is at least $c^2\log(N+1)$. A uniform bound on $L^2E/\kappa$ excludes such a discrepancy at arbitrarily many scales. Under the launch conditions of \bk{1676}{Theorem~96.10}, mean-square convergence of the two readings on each fixed annulus suffices to rule out the extra response (\bk{1677}{Theorem~96.11}).

\sub{The unsolved part of the experiment}
Could \emph{one} finite-range force give the required isolated motion and the comparison just used? The preparation of the reference, the mark's kinetic energy and every record of the encounter must enter the budget. A mark that changes the interaction may invalidate the comparison. A model with no stiffness across order boundaries can evade the bound altogether.

\bottomnote{\textbf{Why this matters}\enspace \bk{1640}{Problem~16} asks for a common physical construction or an explicit failure. The argument is a result about propagation in a specified model. It does not establish that real particles carry observable labels or that every exchange admits this comparison. See \bk{1675}{pp.~1675--1677} and \bk{1681}{Corollary~96.16}.}

\heading{frontier}{Which problems are fundamental?}{17\quad RESEARCH PRIORITIES}
\keyline{\textbf{The central problem is to explain the measuring apparatus.} Can one law of interaction account for both the states we can prepare and the records we can read? Three questions make this aim precise.}

\sub{1\quad What forbids an unseen record from becoming a signal?}
The local energy experiment on \atpage{rates} can fix a single particle's state space. A three-body detector on \atpage{detector} can still reveal an extra sign. Derive from the constitution of a detector which couplings it can use, including those of the clock and the pointer, and show that their action on the measured quantities is fixed by the product data. Explain why the resulting detectors can register every physically relevant distinction.

A useful first result would cover a family of local forces closed under building larger apparatus. If this fails, the informative counterexample would use those same forces for the specimen, the source and the detector, with their resource costs included.

\sub{2\quad How can a finite apparatus justify a claim at every size?}
A small switch can sit beside an arbitrarily large correlated system. Its duration, support, memory and initial correlations must control its action there. The examples on \atpage{tests} explain why a fixed list of successful calibrations cannot settle this. The result on \atpage{cost} explains why a bound for exact statistics may lose its force at a fixed error.

In the growth problem of \atpage{growth}, can local tomography fail at any finite exponent $\gamma$? Under the hypotheses of \atpage{contact}, \thm{1833}{110.6} rules this out if the cone of records over a fixed pure product ray is homogeneous at arbitrarily large widths. This means that linear automorphisms of the cone act transitively on its relative interior. They need not be physical gates. Can the symmetry assumption be removed? Even then, the physical origin of a growth bound would need explaining.

\sub{3\quad What creates the preparations and controls used in the proof?}
Can the available interactions generate enough joint states to justify purification and enough exact transformations to compare them? A test that treats arbitrary state preparation as free has already answered part of this question by assumption. A successful model should identify the source of fresh carriers, account for the fate of discarded records and specify the controls with which one operation can follow another.

If the material realizes only a restricted set of instruments, that restriction is itself a physical prediction. One should identify the missing operation and what it would cost to approximate it.

\bottomnote{\textbf{Scope and priorities}\enspace This ordering is a proposed research agenda. The finite causal framework, the use of probabilities and the existence of composable experiments remain starting assumptions. The program aims to explain the quantum structure within that setting. See \bk{2105}{Problem~12}, \bk{2108}{Problem~15} and \bk{1640}{Problem~16}.}

\heading{estimate}{A first quantitative target for a detector}{18\quad FROM AN EXACT ASSUMPTION TO AN ERROR BOUND}
How well can a detector distinguish preparations that agree on all product tests? The following elementary estimate identifies the quantities a microscopic model would have to control.

\sub{Follow one measurement through the apparatus}
Fix a binary outcome of probability $e(z)$ on input $z$. Use the same detector and independently prepared equipment throughout. Let $z_0=z$ and let $z_j$ be the full state after step $j$, including classical records. The first step includes adding the equipment. Keep all branches, without conditioning on a rare success. Let $q_j$ list product probabilities at stage $j$, with a constant coordinate for offsets. Its size may vary with $j$.

Suppose the same matrices $M_j$ work for all allowed inputs at each stage, with
\[
       q_j(z_j)=M_jq_{j-1}(z_{j-1})+r_j(z),\qquad
       \|r_j(z)\|_\infty\leq\eta_j .
\]
For a single calibrated row $a$, require on all inputs that $|e(z)-a q_n(z_n)|\leq\alpha$. The two conditional means on \atpage{detector} give such a row. A small gap between them amplifies reading errors.

\sub{Which errors reach the final reading?}
Set $b_n=a$ and propagate the row backwards by $b_{j-1}=b_jM_j$. Each $b_j$ now expresses how strongly errors at step $j$ affect the final result. Substitution gives
\[
         a q_n(z_n)=b_0 q_0(z)+\sum_{j=1}^n b_j r_j(z).
\]
Subtract the expressions for $z$ and $z'$. The triangle inequality gives the promised test.
\keyline{\[
 |e(z)-e(z')|\leq
 \|b_0\|_1\,\|q_0(z)-q_0(z')\|_\infty
       +2\alpha+2\sum_{j=1}^n\|b_j\|_1\eta_j .
\]
If the input tables agree, only the last two terms remain. A larger difference in true probabilities contradicts at least one assumption. Finite samples require a separate allowance for statistical uncertainty.}

\sub{The hard step is obtaining the estimates}
In the sign example on \atpage{detector}, the input tables agree and $|e(z)-e(z')|=1$. Any proposed description of that detector must therefore have $\alpha+\sum_j\|b_j\|_1\eta_j\geq1/2$. Accurate tests on independently prepared inputs alone cannot exclude such an error.

The research task is to bound the residuals and their amplification from local forces, timing and memory for a family of detectors that can register all outcomes of interest. Simply assuming small residuals on unknown inputs would leave the central physical question unanswered.

\bottomnote{\textbf{What this would establish}\enspace A uniform estimate would control the extra information accessible to the specified detectors. A further argument would still be needed to construct a common quantum model of the states and devices. The two tasks have different conclusions.}

\heading{aim}{What would count as an explanation?}{19\quad LONG-TERM AIM}
The long-term aim is a theorem about a class of laboratories. Its premises would specify the constituents, interactions and resources of the source, reference, clock and detector as well as the system under observation. The two statements below are research goals.

\sub{An exact target}
Derive a common quantum description for all finite experiments and determine its freedom up to changes of coordinates preserving the predictions. Three requirements must hold together.

\entry{1}{\textbf{Completeness.} Assign a complex Hilbert space to each system. Density matrices must capture every observable difference between preparations. Joining systems gives compatible tensor products, including for experiments with idle references.}
\entry{2}{\textbf{Probabilities and dynamics.} Each outcome has a completely positive map. The maps in a test sum to a trace-preserving channel. The output trace gives the probability. For a nonzero probability the normalized output predicts later tests. One assignment must respect sequential and parallel composition.}
\entry{3}{\textbf{Physical reach.} Characterize which instruments the allowed controls realize exactly, which can only be approached, and how much time, memory and measurement capacity they cost. To conclude full instrument availability one must derive sufficient control.}

\sub{A target for imperfect experiments}
Fix the division into physical ports, independent bounds on their Hilbert space dimensions and the preparation and measurement standards. For each laboratory with calibration errors at most $\varepsilon$, seek one quantum model $Q$ respecting those constraints. For every budget $B$ of register size, circuit depth and reference access, require its predictions on the allowed circuits $\mathcal C_B$ to satisfy
\[
   \sup_{C\in\mathcal C_B}
      \tfrac12\sum_x |p_{\rm lab}(x\mid C)-p_Q(x\mid C)|
           \leq f(B,\varepsilon),
       \qquad \lim_{\varepsilon\downarrow0} f(B,\varepsilon)=0 .
\]
The limit is for fixed $B$. The same device must have the same representation in every circuit, including when the budget increases. Any memory it uses must be included in the model. Choose the calibration tests independently of the predictions at issue and derive an explicit $f$ from the physical bounds.

The estimate on \atpage{estimate} controls what one pointer can reveal. It leaves open whether the tables for different experiments can be represented by a common assignment of states and operations.

\sub{How could the proposed theorem fail?}
Look for laboratories obeying the proposed physical bounds with calibration errors tending to zero. If at one fixed budget every admissible model misses at least one probability by a fixed positive amount, the theorem fails. The erasers on \atpage{benchmark} illustrate this test.

\bottomnote{\textbf{Current evidence and limits}\enspace \thm{529}{50.3} gives linear errors in a specified two-table experiment on fixed registers, with constants depending on the tests and gaps. The proposed uniform result remains open. See \bk{2100}{Problem~5} on stability and \bk{1640}{Problem~16} on tracking a physical carrier. The target leaves open which microscopic dynamics nature realizes.}

\heading{benchmark}{What could six input states certify?}{20\quad A BENCHMARK FOR THE PROGRAM}
Return to the two erasers. An engineer can test each on six qubit inputs in isolation. A user will apply one of them to half of an entangled state. What can the engineer promise about the difference between the two devices in any joint measurement?

\sub{A calculation inside complex quantum theory}
Let $\Delta$ be the difference of two qubit channels. For $\sigma_1=X,\sigma_2=Y,\sigma_3=Z$, prepare the six states $\rho_{j,\pm}=(I\pm\sigma_j)/2$. Let $\delta$ be the largest trace distance between corresponding outputs.
\[
        \tfrac12\|\Delta(\rho_{j,\pm})\|_1\leq\delta.
\]
Trace distance is the largest probability difference for a binary outcome. Suppose each Pauli measurement on each output gives a difference at most $\eta$ for its positive outcome. The Bloch vectors then differ by at most $2\eta$ per coordinate. Since trace distance is half their Euclidean distance, $\delta\leq\sqrt3\,\eta$.

For an arbitrary joint state $\rho_{AR}$ put $\sigma_0=I$ and $R_j=\tr_A[(\sigma_j\otimes I_R)\rho_{AR}]$. Then
\[
       \rho_{AR}=\sum_{j=0}^{3}\frac{\sigma_j}{2}\otimes R_j,\qquad
       R_0=\rho_R,\qquad \|R_j\|_1\leq1 .
\]
For $j>0$, $R_j$ is the difference of two positive operators whose traces sum to one. Also, $\sigma_j/2$ is half the difference of the corresponding inputs, while $I/2$ is half their sum. The triangle inequality gives $\tfrac12\|\Delta(\sigma_j/2)\|_1\leq\delta$ for all four terms. Hence
\[
   \tfrac12\big\|(\Delta\otimes\id_R)(\rho_{AR})\big\|_1
      \leq \sum_{j=0}^{3}\tfrac12\|\Delta(\sigma_j/2)\|_1\,\|R_j\|_1
      \leq 4\delta.
\]
\keyline{\textbf{A prediction.} If the eighteen local probability differences are all at most $0.001$, the difference for any one joint outcome is below $0.007$. The estimate holds for a single use of the device with an arbitrarily large finite reference.}

\sub{What a reconstruction would have to add}
The four terms exhaust the joint state, and the map calibrated in isolation acts on each term. In the example on \atpage{exchange}, all eighteen local differences vanish, yet a joint probability changes from zero to one. How well could a quantum model fit those data?

Fix ideal qubit preparations and Pauli axes. Require the same two memoryless qubit channels in every circuit and a common joint input and readout for the comparison. If a model fits each of these local and joint probabilities within $\varepsilon$, its local differences are at most $2\varepsilon$ and its joint difference at least $1-2\varepsilon$. Thus $1-2\varepsilon\leq8\sqrt3\,\varepsilon$, or $\varepsilon\geq 1/(2+8\sqrt3)\approx0.063$.

\bottomnote{\textbf{Status of the calculation}\enspace This illustrative estimate assumes ordinary complex quantum mechanics, ideal input states and calibrated Pauli axes. It bounds differences of probabilities. Finite sampling and uncertainty in the preparation and measurement standards would need separate error bounds. No optimal constant is claimed.}

\heading{reading}{Where to start and what to check}{21\quad READING GUIDE AND SOURCES}
\textbf{Primary source.} Yangcheng Li, \href{\edition/monograph.pdf}{\titlestudy}, v137, 2 January 2027. See the \href{\site}{12 volumes}, \href{\edition/guide.pdf}{reading guide} and \bk{2173}{concordance} of \href{\site\#related}{25 papers} with 206 chapters. Result numbers link to the collected edition.

\begingroup\smalltype
\renewcommand{\arraystretch}{1.26}
\begin{tabularx}{\linewidth}{@{}>{\bfseries}l X l@{}}
\toprule
Volumes & \textbf{Question to follow} & \textbf{Suggested entry points}\\
\midrule
I--II & Which comparison gives the full quantum theory? & \bk{20}{1.2}, \bk{50}{Section 10}, \bk{51}{11.1}, \bk{211}{24.6}\\
III--IV & How much error or hardware is necessary? & \bk{405}{35.1}, \bk{529}{50.3}, \bk{540}{51.1}, \bk{565}{53.1}, \bk{571}{53.7}\\
V--VI & Can a perfect swap leave records undetected? & \bk{738}{69.8}, \bk{1072}{69.294}, \bk{1074}{Eq.~69.503}\\
VII & What does control of an interaction imply? & \bk{1179}{70.53}, \bk{1196}{70.65}, \bk{1317}{73.1}, \bk{1348}{77.2}\\
VIII & What can conservation and detection explain? & \bk{1385}{79.1}, \bk{1431}{81.1}, \bk{1467}{82.17}, \bk{1677}{96.11}\\
IX & Which experiment separates two devices? & \bk{1698}{97.7}, \bk{1747}{100.1--2}, \bk{1783}{103.1}\\
X--XI & Where does the dimension bound come from? & \bk{1858}{116.3}, \bk{2001}{154.1}, \bk{2018}{158.7}, \bk{2069}{158.39}\\
XII and index & Which problems remain open? & \bk{2105}{Problem~12}, \bk{2170}{index}, \bk{2171}{proof guide}\\
\bottomrule
\end{tabularx}
\par\endgroup

{\fontsize{10.2}{12.6}\selectfont\textbf{Four companion papers by Y.~Li (2026)}\enspace
\paper{2612.03314v1}{Ordinary purification convertibility}\sep
\paper{2612.03320v1}{Two destructive measurements}\sep
\href{https://liyc-math.github.io/papers/quantum-instruments-before-local-tomography-retaining-and-replacing-physical-carriers/v1/record.html}{Retaining and replacing physical carriers}\sep
\href{https://liyc-math.github.io/papers/quantum-reconstruction-from-a-short-exchange/v1/record.html}{Short exchanges}.\par}

\sub{Selected references}
\begingroup\fontsize{9.6}{11.4}\selectfont\setlength{\parskip}{2.6pt}
\src{1}{L.~Hardy, \art{quant-ph/0101012}{\emph{Quantum Theory From Five Reasonable Axioms}}, arXiv:quant-ph/0101012 (2001).}
\src{2}{L.~Masanes and M.~P.~M\"uller, \journal{10.1088/1367-2630/13/6/063001}{\emph{A derivation of quantum theory from physical requirements}}, New J.\ Phys.\ \textbf{13}, 063001 (2011).}
\src{3}{G.~Chiribella, G.~M.~D'Ariano and P.~Perinotti, \art{0908.1583}{\emph{Probabilistic theories with purification}}, Phys.\ Rev.\ A \textbf{81}, 062348 (2010). See Lemma~21 in the arXiv version.}
\src{4}{G.~Chiribella, G.~M.~D'Ariano and P.~Perinotti, \journal{10.1103/PhysRevA.84.012311}{\emph{Informational derivation of quantum theory}}, Phys.\ Rev.\ A \textbf{84}, 012311 (2011).}
\src{5}{K.~Nakahira, \art{2605.23217v2}{\emph{Two Operational Principles Single Out Quantum Theory}}, arXiv:2605.23217v2 (2026).}
\src{6}{H.~Barnum, M.~P.~M\"uller and C.~Ududec, \art{1403.4147}{\emph{Higher-order interference and single-system postulates characterizing quantum theory}}, New J.\ Phys.\ \textbf{16}, 123029 (2014).}
\src{7}{G.~de la Torre, L.~Masanes, A.~J.~Short and M.~P.~M\"uller, \art{1110.5482}{\emph{Deriving quantum theory from its local structure and reversibility}}, Phys.\ Rev.\ Lett.\ \textbf{109}, 090403 (2012).}
\src{8}{L.~Hardy and W.~K.~Wootters, \journal{10.1007/s10701-011-9616-6}{\emph{Limited Holism and Real-Vector-Space Quantum Theory}}, Found.\ Phys.\ \textbf{42}, 454--473 (2012).}
\src{9}{H.~Barnum, M.~A.~Graydon and A.~Wilce, \art{2308.16494}{\emph{Locally Tomographic Shadows (Extended Abstract)}}, EPTCS \textbf{384}, 47--57 (2023).}
\src{10}{M.~Erba and P.~Perinotti, \art{2411.15964v4}{\emph{The composition rule for quantum systems is not the only possible one}}, arXiv:2411.15964v4 (2026).}
\src{11}{A.~Streltsov, \art{2612.41279v1}{\emph{Quantum theory from correlations}}, arXiv:2612.41279v1 (2026).}
\src{12}{S.~Ishizaka and T.~Hiroshima, \art{0807.4568}{\emph{Asymptotic teleportation scheme as a universal programmable quantum processor}}, Phys.\ Rev.\ Lett.\ \textbf{101}, 240501 (2008).}
\endgroup

\bottomnote{\textbf{Preparation of this article}\enspace OpenAI's ChatGPT drafted and edited the English text and prepared the \LaTeX{} source using the author's research manuscript and the cited literature. The \bk{3}{preface} describes AI assistance in the underlying research. Full hypotheses and proofs are available at \href{\site}{liyc-math.github.io/quantum-reconstruction.html}.}
\label{lastpage}
\end{document}